\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=2.6cm]{geometry}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{lemma}{Lemma}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[lemma]{Remark}

\newcommand{\cM}{\mathcal{M}}
\newcommand{\alphset}{\operatorname{alph}}
\newcommand{\rel}{\operatorname{rel}}
\newcommand{\E}{\mathbb{E}}

\title{Upper bounds for the Chv\'atal--Sankoff constants $\gamma_k$, $k\ge3$\\[2pt]
\large Lueker's canonicity machine beyond the binary alphabet}
\author{David Niedbala Giraudin\\
\small ORCID 0009-0009-1526-1178 \quad --- \quad Independent researcher, Meaux, France}
\date{20 September 2026\\ \small revised 21 September 2026; note added 31 October 2026}

\begin{document}
\maketitle

\begin{abstract}
Lueker (J.~ACM 56(3), 2009) constructed a family of finite-state machines $\cM_h$ whose
associated transfer matrices yield upper bounds on the Chv\'atal--Sankoff constants $\gamma_k$, and
proved (his Theorem~3.26) that these bounds converge to $\gamma_k$ for \emph{every} alphabet size $k$.
He published values only for $k=2$. For $k\ge3$ the best upper bounds we have been able to find in
the literature are still those of Dan\v{c}\'{\i}k's 1994 thesis, thirty-two years on: subsequent work
generalising Lueker has generalised his Section~2, the lower bound. We implement $\cM_h$ for
arbitrary $k$. One ingredient has no binary analogue --- the generating function of a truncation
class when \emph{both} sides of a minimal match pair are truncated --- and we derive it (Lemma~2).
We then give a reduction by \emph{relative forms} under which the transition multiplicities of the
transfer matrix are falling factorials in $k$ (Lemma~3); one alphabet-free construction
consequently determines the exact matrix for every $k$. We obtain improved upper bounds for
$k=3,\dots,15$, each supported by a Collatz--Wielandt certificate verified in exact rational
arithmetic.
\end{abstract}

\section{Results}

Let $\Sigma=\{0,\dots,k-1\}$ and let $L_{n,n}$ be the length of a longest common subsequence of two
independent uniform random words of length $n$ over $\Sigma$. By subadditivity
$\E[L_{n,n}]/n\to\gamma_k$~\cite{CS}. The constants are not known.

\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$k$ & $h$ & Dan\v{c}\'{\i}k 1994 & this note & gain & gain\\
\midrule
 3 & 4 & 0.765803 & \textbf{0.747886276} & 0.017917 & 2.34\%\\
 4 & 4 & 0.708236 & \textbf{0.689063947} & 0.019172 & 2.71\%\\
 5 & 4 & 0.664428 & \textbf{0.645032787} & 0.019395 & 2.92\%\\
 6 & 3 & 0.629316 & \textbf{0.618256822} & 0.011059 & 1.76\%\\
 7 & 3 & 0.600184 & \textbf{0.589456726} & 0.010727 & 1.79\%\\
 8 & 3 & 0.575407 & \textbf{0.565041150} & 0.010366 & 1.80\%\\
 9 & 3 & 0.553937 & \textbf{0.543937275} & 0.010000 & 1.81\%\\
10 & 3 & 0.534855 & \textbf{0.525416942} & 0.009438 & 1.76\%\\
11 & 3 & 0.517842 & \textbf{0.508964025} & 0.008878 & 1.71\%\\
12 & 3 & 0.502591 & \textbf{0.494199896} & 0.008391 & 1.67\%\\
13 & 3 & 0.488800 & \textbf{0.480838934} & 0.007961 & 1.63\%\\
14 & 3 & 0.476198 & \textbf{0.468660628} & 0.007537 & 1.58\%\\
15 & 3 & 0.464619 & \textbf{0.457491357} & 0.007128 & 1.53\%\\
\bottomrule
\end{tabular}
\end{center}

Every bound in the fourth column is certified in the sense of Section~6: it is the value of
$2\log(kz_0)/\log\lambda$ for an explicit rational $z_0$ and an explicit rational $\lambda$ for which
the inequality $A_{z_0}v\le\lambda v$ has been checked coordinatewise in exact rational arithmetic.

\section{Background, and why the gap existed}

The framework is that of Chv\'atal and Sankoff~\cite{CS}: writing $G(n,\ell)$ for the number of pairs
of words of total length $n$ whose longest common subsequence has length at least $\ell$, if
$G(2n,yn)=o(k^{2n})$ then $\gamma_k\le y$. All published upper bounds bound $G$ by counting lists of
\emph{minimal match pairs}, the difficulty being to control the overcounting.

Dan\v{c}\'{\i}k~\cite{D} and Dan\v{c}\'{\i}k--Paterson~\cite{DP} control it by \emph{domination}; for
$k=2$ a hand-built 52-state automaton gives $\gamma_2\le0.837623$, and a much coarser three-class
system gives the values for $3\le k\le15$ that are still quoted today (see for instance~\cite{R}).

Lueker~\cite{L} replaces domination by \emph{canonicity}: the canonical longest common subsequence
obtained by backtracking through the dynamic programming table with the fixed priority (up, left,
diagonal). Every pair of words has exactly one canonical decomposition (his Lemma~3.4), which
domination does not provide --- indeed his Conjecture~3.19, that a pair is generated by only one
undominated list, is false for every $k\ge3$, and he gives counterexamples. His machine $\cM_h$
remembers the last $h$ characters of each word and the last $h$ differences in the final row and
column of the table. His Theorem~3.26 states that the bounds converge to $\gamma_k$ for arbitrary
$k$; his Table~II is binary.

The subsequent literature generalised the \emph{other} half of his paper. Kiwi and Soto~\cite{KS}
extended his Section~2 --- the lower-bound recurrence --- to arbitrary alphabet size and number of
strings, and that extension has become the standard tool for lower bounds. Section~3 was apparently
never revisited for $k\ge3$. Professor Kiwi has confirmed (personal communication, 19 September 2026)
that they neither implemented nor considered it, and that they know of no obstruction.

\section{The machine}

We recall $\cM_h$ only as far as needed. A \emph{minimal match pair} is $p=(ua,va)$ with
$a\in\Sigma$, $a\notin\alphset(u)\cup\alphset(v)$ and $\alphset(u)\cap\alphset(v)=\emptyset$. The map $\mu$
truncates each side of $p$ from the left to at most $h$ characters; $M_0$ denotes the (finite) set of
minimal match pairs with both sides of length at most $h$. A state is $q=(x,y,dx,dy)$ with
$x,y\in\Sigma^h$ and $dx,dy\in\{0,1\}^h$, and $\delta$ is computed as in \cite[Fig.~7]{L}: the
limited-history table is extended, missing entries being replaced by the lower bounds available, and
the input is accepted exactly when the canonical backtracking from the new corner returns to the
stored corner.

\begin{remark}[implementation note]
The canonicity test of \cite[Fig.~7]{L} is printed as \texttt{while} $i\ge h$ \texttt{and} $j\ge h$.
Read literally the loop continues past $(h,h)$ into the region where the limited-history table holds
no values, and every input is rejected. The intended semantics --- backtrack while strictly outside
the stored corner, then test arrival at $(h,h)$ --- is \texttt{while} $i>h$ \texttt{or} $j>h$. With
this reading the machine reproduces Table~II of~\cite{L} exactly; see Section~7.
\end{remark}

By \cite[Thm.~3.3]{L}, if $z\in(0,1/k)$ and $\lambda(z)\in(0,1)$ bounds the growth of the generating
function of accepted lists, then
\begin{equation}\label{eq:bound}
\gamma_k\ \le\ \frac{2\log(kz)}{\log\lambda(z)}.
\end{equation}
Both logarithms are negative, so the right-hand side is \emph{increasing} in $\lambda$:
overestimating $\lambda$ overestimates the bound, which is the safe direction. This is what makes the
certificates of Section~6 sufficient.

\section{\texorpdfstring{The truncation weights for $k\ge3$}{The truncation weights for k >= 3}}

The transfer matrix is $A_z=(a_{q,q'})$ with
$a_{q,q'}=\sum_{p\in M_0}w_{\mu,z}(p)\,[\delta(q,p)=q']$, where
$w_{\mu,z}(p)=\sum_{\mu(p')=p}z^{s(p')}$ sums over all minimal match pairs truncating to~$p$
\cite[eq.~(36)]{L}. For $k=2$ a minimal match pair always has one side of length~1, so at most one
side is ever truncated and $w_{\mu,z}$ is immediate. For $k\ge3$ both sides can be truncated at once,
and the two extensions are not independent: they may not share a letter. This is the only step of
\cite[Sec.~3]{L} that does not carry over verbatim.

\begin{lemma}\label{lem:w}
Let $p=(ua,va)\in M_0$, $\ell_u=|ua|$, $\ell_v=|va|$, $A=\alphset(u)$, $B=\alphset(v)$ and
$f=k-1-|A|-|B|$. Then
\[
w_{\mu,z}(p)=
\begin{cases}
z^{\ell_u+\ell_v}, & \ell_u<h,\ \ell_v<h,\\[4pt]
\dfrac{z^{\ell_u+\ell_v}}{1-(|A|+f)z}, & \ell_u=h,\ \ell_v<h,\\[10pt]
\dfrac{z^{\ell_u+\ell_v}}{1-(|B|+f)z}, & \ell_v=h,\ \ell_u<h,\\[10pt]
\displaystyle z^{2h}\sum_{r+s\le f}\binom{f}{r}\binom{f-r}{s}\,e_{|A|}(r)\,e_{|B|}(s), & \ell_u=\ell_v=h,
\end{cases}
\]
where $e_a(r)=\sum_{j=0}^{r}\binom{r}{j}(-1)^{r-j}\bigl(1-(a+j)z\bigr)^{-1}$.
\end{lemma}

\begin{proof}
The preimages of $p$ under $\mu$ are the minimal match pairs $(w\,ua,\ w'\,va)$ with
$w,w'\in\Sigma^*$, subject to $a\notin\alphset(w\,u)\cup\alphset(w'v)$ and
$\alphset(w\,u)\cap\alphset(w'v)=\emptyset$. Let $F$ be the set of $f$ letters outside $\{a\}\cup A\cup B$.
The constraints are exactly $\alphset(w)\subseteq A\cup F$, $\alphset(w')\subseteq B\cup F$ and
$\alphset(w)\cap\alphset(w')\cap F=\emptyset$. If $\ell_u<h$ no truncation occurred on the top, so $w$ is
empty; likewise for the bottom. This gives the first three cases, the geometric series counting words
over $A\cup F$ (resp.\ $B\cup F$).

In the fourth case put $P=\alphset(w)\cap F$ and $Q=\alphset(w')\cap F$; the constraint is
$P\cap Q=\emptyset$. For fixed $P$, the generating function of words $w$ with
$\alphset(w)\subseteq A\cup P$ and $\alphset(w)\cap F=P$ is, by inclusion--exclusion over the subsets of
$P$, $\sum_{P'\subseteq P}(-1)^{|P|-|P'|}\bigl(1-(|A|+|P'|)z\bigr)^{-1}=e_{|A|}(|P|)$, which depends
on $P$ only through $|P|$. Summing over ordered pairs of disjoint subsets of $F$ of cardinalities $r$
and $s$, of which there are $\binom{f}{r}\binom{f-r}{s}$, gives the stated expression; the factor
$z^{2h}$ accounts for $ua$ and $va$ themselves.
\end{proof}

That the summand depends only on the \emph{cardinalities} $r,s$ is what makes the computation
feasible: the double sum has $O(f^2)$ terms instead of $3^f$.

\section{\texorpdfstring{Relative forms, and one construction for every $k$}{Relative forms, and one construction for every k}}

Canonical states have letter set $\{0,\dots,m-1\}$ for some $m$. For $p\in M_0$ let $\rel_m(p)$ be
obtained by keeping the letters ${<}\,m$ and renumbering the letters ${\ge}\,m$ by order of first
appearance, reading the top component then the bottom one; let $\varphi(p)$ be the number of letters
so renumbered.

\begin{lemma}\label{lem:rel}
Let $q$ be a canonical state with $m$ letters.
\begin{enumerate}
\item[(i)] $\delta(q,p)$, its canonical class, and the pair $(\ell_u,\ell_v,|A|,|B|)$ depend on $p$
only through $\rel_m(p)$.
\item[(ii)] For each relative form $r$ with $\varphi(r)=\varphi$, the number of $p\in M_0$ with
$\rel_m(p)=r$ is the falling factorial $(k-m)(k-m-1)\cdots(k-m-\varphi+1)$, which vanishes as soon as
$\varphi>k-m$.
\end{enumerate}
\end{lemma}

\begin{proof}
Two symbols with the same relative form differ by a permutation of $\Sigma$ fixing
$\{0,\dots,m-1\}$ pointwise. The computation of $\delta$ uses only equality tests between characters,
so it commutes with any permutation of $\Sigma$; one fixing the letters of $q$ leaves $q$ unchanged,
whence (i). For (ii), such a symbol is obtained from $r$ by choosing the images of its $\varphi$ fresh
letters among the $k-m$ letters absent from $q$, injectively and in the prescribed order of first
appearance.
\end{proof}

\begin{corollary}
Each entry of the aggregated transfer matrix is
$\sum_\varphi N_\varphi\,(k-m)(k-m-1)\cdots(k-m-\varphi+1)$, where $N_\varphi$ is the number of
accepted relative forms with $\varphi$ fresh letters. A single alphabet-free construction,
enumerating relative forms rather than symbols, therefore determines the exact matrix for every $k$;
the terms with $\varphi>k-m$ vanish of their own accord, and the states that become unreachable are
removed by a graph traversal.
\end{corollary}

\begin{corollary}
The transition structure is independent of $k$ once $k\ge4h-2$. Indeed $m\le2h-1$, because the two
words stored in a state end with the same character --- the match character of the last pair read
--- and $\varphi\le2h-1$, because a minimal match pair with both sides of length at most $h$ uses at
most $(h-1)+(h-1)+1$ distinct letters.
\end{corollary}

At $h=3$ both bounds are attained ($m_{\max}=\varphi_{\max}=5$), so the threshold is exactly $10$. We
stress what does \emph{not} stabilise: the multiplicities themselves are polynomials in $k$ and keep
changing. At $h=3$, 24\,628 of the 28\,467 entries of the aggregated matrix differ between two
consecutive values of $k$.

\section{Certificates}

For a nonnegative matrix $A$ and any vector $v>0$ one has $\rho(A)\le\max_i(Av)_i/v_i$
(Collatz--Wielandt), whatever the provenance of $v$; this is the criterion Lueker uses
\cite[eq.~(41)]{L}. We take $z_0$ rational, compute an approximate Perron vector in floating point,
round it to a rational vector $v>0$ with denominator $10^8$, and then evaluate
$\lambda=\max_i(A_{z_0}v)_i/v_i$ and verify $A_{z_0}v\le\lambda v$ coordinatewise \emph{in exact
rational arithmetic}. By the monotonicity noted after~\eqref{eq:bound}, $2\log(kz_0)/\log\lambda$ is
then a valid upper bound for $\gamma_k$. No floating-point error analysis is required.

\begin{center}
\small
\begin{tabular}{rrrrlrr}
\toprule
$k$ & $h$ & states & entries & $z_0$ & $\lambda$ (exact, shown truncated) & bound\\
\midrule
 3 & 4 &  5116 &  366370 & 18207/100000 & 0.198447797322 & 0.747886276\\
 4 & 4 &  9427 & 2914973 & 1753/12500   & 0.186757381843 & 0.689063947\\
 5 & 4 & 11093 & 7053339 & 11493/100000 & 0.179474183475 & 0.645032787\\
 6 & 3 &   316 &   28466 & 2281/25000   & 0.142411285045 & 0.618256822\\
 7 & 3 &   316 &   28467 & 8027/100000  & 0.141441938103 & 0.589456726\\
 8 & 3 &   316 &   28467 & 3593/50000   & 0.140931417339 & 0.565041150\\
 9 & 3 &   316 &   28467 & 6519/100000  & 0.140772426086 & 0.543937275\\
10 & 3 &   316 &   28467 & 2987/50000   & 0.140719207043 & 0.525416942\\
11 & 3 &   316 &   28467 & 69/1250      & 0.140796270761 & 0.508964025\\
12 & 3 &   316 &   28467 & 1027/20000   & 0.140933803949 & 0.494199896\\
13 & 3 &   316 &   28467 & 1201/25000   & 0.141122452238 & 0.480838934\\
14 & 3 &   316 &   28467 & 1129/25000   & 0.141340858176 & 0.468660628\\
15 & 3 &   316 &   28467 & 4263/100000  & 0.141596014720 & 0.457491357\\
\bottomrule
\end{tabular}
\end{center}

\section{Validation}

\paragraph{Reproduction of Table II.}
Our implementation, run for $k=2$, returns 7, 98 and 1020 accepting states at $h=2,3,4$, matching
\cite[Table~II]{L}, and certified values $\lambda=0.131204212$, $0.177752613$, $0.217017514$ against
the published $0.131204211$, $0.177752610$, $0.217017510$. Our values \emph{exceed} the published ones
--- the safe direction --- by less than $4\cdot10^{-9}$, the difference being the rounding of the
certificate vector. The resulting bounds $0.845855$, $0.839250$, $0.835072$ agree with the published
six decimals.

\paragraph{Thirteen further published values.}
The framework~\eqref{eq:bound} was calibrated beforehand against the Chv\'atal--Sankoff bounds of 1975
and 1983 for $k=2,\dots,6$ --- computed $0.905118$, $0.829982$, $0.772908$, $0.727666$, $0.690556$ and
$0.866595$, $0.786473$, $0.729705$, $0.686117$, $0.650983$ against published $0.90512$, $0.82999$,
$0.77291$, $0.72767$, $0.69056$ and $0.86660$, $0.78648$, $0.72971$, $0.68612$, $0.65099$ --- and
against the values attributed to Deken in \cite[Fig.~4.2]{D} for $k=3,4,5$, obtained by taking
minimal match pairs alone: $0.776817$, $0.718092$, $0.673221$ against $0.77682$, $0.71810$, $0.67323$.

\begin{remark}
For $k=2$ the same computation gives $\lambda(z)=2z^2(1+z)/(1-z)$ and hence $0.860191$, not the
$0.85750$ listed for Deken in \cite[Fig.~4.2]{D}. The reconstruction of \cite[Sec.~4.2]{D} therefore
does not reproduce that particular entry, and it should not be used as a calibration point.
\end{remark}

\paragraph{End-to-end test.}
For all pairs of words over $\Sigma$ up to a given length we computed the canonical decomposition
directly from the dynamic programming table and checked that $\cM_h$ accepts it; and, conversely,
that lists of minimal match pairs of total size at most $h$ that are not canonical are rejected, as
required by \cite[Def.~3.12(2)]{L}. Over $(k,h)$ equal to $(2,3)$, $(2,4)$, $(2,6)$, $(3,3)$, $(3,4)$
and $(4,3)$ this covers 56\,788 canonical decompositions: \textbf{none is rejected}, and of the 195
short lists tested (four of them not canonical) \textbf{none is wrongly accepted}. This is the test
that would invalidate the bounds, since coverage of $\Sigma^*$ is what \cite[Thm.~3.3]{L} requires.

\paragraph{The falling-factorial law.}
Corollary~4 was checked against direct constructions: 85\,401 comparisons of individual matrix
entries at $k=7,8,9$, no discrepancy. The alphabet-free construction was then compared entry by entry
with the direct one for $k=3,4,5,7,10,15$: identical state sets (including the smaller ones, 249
states at $k=3$ and 309 at $k=4$) and identical multiplicities throughout.

\paragraph{Internal consistency.}
The bounds are strictly decreasing in $k$. Kiwi, Loebl and Matou\v{s}ek~\cite{KLM} proved
$\sqrt{k}\,\gamma_k\to2$; our $\sqrt{k}\times{}$bound increases monotonically and stays below~2:

\begin{center}
\small
\begin{tabular}{rrrr}
\toprule
$k$ & bound & $\sqrt{k}\cdot$bound & $\sqrt{k}\cdot$Dan\v{c}\'{\i}k\\
\midrule
 3 & 0.747886276 & 1.29538 & 1.32641\\
 4 & 0.689063947 & 1.37813 & 1.41647\\
 5 & 0.645032787 & 1.44234 & 1.48571\\
 6 & 0.618256822 & 1.51441 & 1.54150\\
 7 & 0.589456726 & 1.55956 & 1.58794\\
 8 & 0.565041150 & 1.59818 & 1.62750\\
 9 & 0.543937275 & 1.63181 & 1.66181\\
10 & 0.525416942 & 1.66151 & 1.69136\\
11 & 0.508964025 & 1.68804 & 1.71749\\
12 & 0.494199896 & 1.71196 & 1.74103\\
13 & 0.480838934 & 1.73369 & 1.76239\\
14 & 0.468660628 & 1.75357 & 1.78177\\
15 & 0.457491357 & 1.77186 & 1.79946\\
\bottomrule
\end{tabular}
\end{center}

\section{Limitations}

The bounds for $k\ge6$ are computed at $h=3$, the first rung of the ladder. At $k=3$ the ladder reads
$0.764971$ ($h=2$), $0.754807$ ($h=3$), $0.747886$ ($h=4$); at $k=4$, $0.696850$ ($h=3$) and
$0.689064$ ($h=4$); at $k=5$, $0.653114$ ($h=3$) and $0.645033$ ($h=4$). Each further rung is worth
roughly $0.007$--$0.008$. We did not reach $h=4$ for $k\ge6$: the number of relative forms per state
at $h=4$ is 81, 414, 1895, 7740, 28\,149, 91\,226, 264\,699, 693\,480 for $m=0,\dots,7$, and with
some $10^4$ states this puts $k=6$ at about $4\cdot10^8$ evaluations of $\delta$ and $k=7$ at about
$2\cdot10^9$. These are not bounds of the method, only of the hardware used here; anyone with more
compute will improve every line of the table.

For $k=2$ we reproduce~\cite{L} and add nothing: his $h=8$ machine has 6.4 million accepting states
and gives $\gamma_2\le0.826280$.

\section{Code}

A single self-contained script, \texttt{VERIF\_CS.py}, rebuilds the machine from scratch, self-tests
against Table~II of~\cite{L}, and re-verifies $A_{z_0}v\le\lambda v$ in exact rational arithmetic. It
shares no code with the program that produced the bounds. As distributed it covers twelve of the
thirteen lines of the table --- the ten lines at $h=3$, together with $k=3$ and $k=4$ at $h=4$ --- in
a few minutes, and reproduces each of them to the last digit printed here. The thirteenth line, $k=5$
at $h=4$, has 11\,093 states and some $7\cdot10^6$ matrix entries and does not fit in a single short
session; it was re-verified with the script's own routines in a checkpointed run of about a quarter of an
hour, which reconstructs the same automaton (11\,093 states, 7\,053\,339 entries) and the same
certificate. All thirteen lines have thus been reproduced, to the last digit printed here, along a
second code path. We note the limit of this independence in any case: the two programs were written
by the same author from the same reading of \cite[Fig.~7]{L}, so they are independent as code paths,
not as readings. The script is attached to this deposit as \texttt{anc/VERIF\_CS.py} (Python~3 and
numpy, no argument); the line $k=5$, $h=4$ is obtained by uncommenting one line.

\section*{Note added, 31 October 2026}

This note was circulated in the version above on 20 and 21 September 2026. On 25 October 2026,
L.~Jack made public a repository~\cite{J} with upper bounds for $3\le k\le15$ obtained from the same
machine of Lueker. For $k=3,4$ ($h\le4$) and $k=6,\dots,15$ ($h=3$) it reports the same numbers of
states and the same bounds to six decimals as the present note, and for $k=5$, $h=3$ the bound
$0.653115$, which agrees with the value $0.653114$ of Section~8 up to the rounding of the last digit:
an independent confirmation of these computations. It also reports $\gamma_3<0.737495$ ($h=7$) and $\gamma_4<0.679701$ ($h=6$), which
improve the values of the present note for $k=3,4$. For $k=5$ it stops at $h=3$; to our knowledge
the bound $\gamma_5\le0.645033$ ($h=4$) above is the best published one, and for $6\le k\le15$ the
two sets of values coincide.

\section*{Acknowledgements}

I thank Professor Marcos Kiwi for two prompt replies, and in particular for confirming that Section~3
of~\cite{L} had been neither implemented nor considered for $k\ge3$, and that no obstruction was known
to him. The computations and the drafting of this note were carried out with the assistance of an AI
system (Claude, Anthropic); every statement attributed to the literature has been checked against the
primary source cited, and every numerical claim is backed by the certificates of Section~6.

\end{document}